\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.45cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Sharp multiscale directional maximal bounds on semialgebraic varieties},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Directional maximal functions, semialgebraic varieties, polynomial partitioning}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[Multiscale directional maximal bounds]{Sharp multiscale directional maximal bounds on semialgebraic varieties}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\subjclass[2020]{Primary 42B25; Secondary 42B20, 14P10, 14P25}
\keywords{Directional maximal functions, semialgebraic varieties, polynomial partitioning, Grassmannians}
\newcommand{\R}{\mathbb R}

\newcommand{\RP}{\mathbb{RP}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}
\newcommand{\M}{\mathcal M}
\newcommand{\A}{\mathcal A}
\begin{document}
\begin{abstract}
For a nonempty semialgebraic carrier of projective line directions of dimension \(k\), we prove sharp all-radius directional maximal and maximal truncated Hilbert-transform \(L^2\) bounds of orders \(1\), \(\log(2+N)\), and \(N^{(k-1)/(2k)}\) for \(k=0,1,\ge2\), with polynomial dependence on complexity. For \(d\)-plane averages in \(\R^n\), the corresponding sharp class-wide upper bounds are governed by \(\min(k,n-d)\).
\end{abstract}
\maketitle
\section{Introduction and results}
For a nonzero vector $v$ representing a projective direction, consider
\[
 M_V f(x)=\sup_{[v]\in V,\ R>0}\frac1{2R}\int_{-R}^R|f(x-tv)|\dd t .
\]
Rescaling $v$ by a nonzero real number leaves the operator unchanged as $R$ ranges over all positive numbers. Define
\[
 \Phi_0(N)=1,\quad \Phi_1(N)=\log(2+N),\quad
 \Phi_j(N)=N^{(j-1)/(2j)}\quad(j\geq2).
\]
For semialgebraic descriptions in fixed ambient dimension, complexity $D\geq2$ bounds the number, degrees and Boolean expression length of the describing polynomials. Quantifier elimination in a fixed number of variables preserves a power bound in $D$. Constants denoted $D^{O(1)}$ below can depend on fixed dimensions and fixed numbers of vector functions, but not on coefficients, the finite direction count, radii or on the input.

In their survey \cite[Section 7.4, questions (x)--(xii)]{survey}, Di Plinio and Parissis ask for sharp multiscale almost-orthogonality on algebraic carriers, descent within carriers of intermediate dimension, and the sharp multiscale cardinality bound on curves and higher-dimensional varieties. Their subsequent paper \cite[Theorem A and (1.3)]{curves} proves subpower cardinality bounds on general algebraic curves, uniformly in degree, and \cite[Remark 8.2]{curves} discusses the higher-dimensional obstruction: the ambient projection need not remain on the actual carrier. Earlier polynomial partitioning estimates for directional operators along algebraic varieties \cite{varieties} and subspace averages \cite{subspace} provide part of the context. The construction below uses actual fiber endpoints and derivatives, rather than an ambient orthogonal projection. In particular a comparison operator may retain several directions with independent radii. A two-dimensional sampling argument based on conflict moments removes the logarithm that would be lost by a one-step descent.

\begin{theorem}\label{main}
Let $Z\subset\RP^{n-1}$ be nonempty semialgebraic of dimension $k$ and complexity $D$. For all integers $N\geq1$,
\[
 c_n\Phi_k(N)\leq
 \sup_{\substack{V\subset Z\\\#V\leq N}}\norm{M_V}_{2\to2}
 \leq C_nD^{C_n}\Phi_k(N).
\]
For the maximal truncated Hilbert transform
\[
 H_V^*f(x)=\sup_{[v]\in V,\ \varepsilon>0}
 \left|\int_{|t|>\varepsilon} f(x-tv)\frac{\dd t}{\pi t}\right|,
\]
the same statement holds. The orientation of a representative changes only the sign of the integral before taking its absolute value. When $k\geq2$ and $1<p<2$, both operators have sharp worst-case strong $L^p$ growth $N^{((k+1)/p-1)/k}$ up to constants depending on $p,n,D$. For every $k\geq1$ their worst weak $(1,1)$ norm grows linearly in $N$.
\end{theorem}

\begin{theorem}\label{plane}
Let $1\leq d<n$, $\mathcal Z\subset\Gr(d,n)$ be semialgebraic with real dimension $k$ and complexity $D$. Given $\Sigma\subset\mathcal Z$ of at most $N$ planes, set
\[
 M_\Sigma f(x)=\sup_{\sigma\in\Sigma,\ R>0}
 R^{-d}\int_{\sigma\cap B(0,R)}|f(x-h)|\dd\mathcal H^d(h).
\]
Then $\norm{M_\Sigma}_{2\to2}\leq C_nD^{C_n}\Phi_{\min(k,n-d)}(N)$. This order is sharp over carriers of the stated dimension with bounded complexity. In particular in $\Gr(2,4)$ the bound is logarithmic for curves and of fourth-root order for dimensions two through four. 
\end{theorem}

A further result, Theorem~\ref{partition}, gives an almost-orthogonality inequality in terms of an arbitrary separating polynomial on the carrier itself. All estimates hold uniformly over arbitrary finite subsets of the stated carriers, with no separation or distribution hypothesis. For affine vector families, projectivize the nonzero vectors and treat the zero vector as an additional identity operator. For algebraic carriers, $D$ can equivalently be bounded polynomially by the degree of their complex projective Zariski closure (sum of component degrees). Section 3 justifies this complexity convention. Sharpness for plane averages is over the stated carrier class; individual carriers may have smaller growth.

\medskip\noindent\textbf{Organization of the paper.}
Section 2 introduces groups of several vectors with independent radii and proves a fixed-radius comparison. Section 3 develops semialgebraic preparation, branch counting and normalized derivative chains. Section 4 establishes the curve logarithm. Sections 5--6 prepare the relative-derivative estimates and one-marker descent; Section 7 performs frequency sampling for dimensions at least three, and Section 8 proves the two-dimensional base estimate using conflict moments. Section 9 derives almost orthogonality on the actual carrier. Sections 10--13 treat sign multipliers and Hilbert truncations, lower bounds on fixed projective carriers, plane families and exponents below two.

\section{Direction groups and fixed-radius identities}
Use the unitary Fourier transform $\widehat f(\xi)=\int_{\R^n}f(x)e^{-2\pi i x\cdot\xi}\dd x$, so $\|\widehat f\|_2=\|f\|_2$ and the one-dimensional Hilbert kernel $\mathrm{p.v.}\,1/(\pi t)$ has multiplier $-i\operatorname{sgn}(\xi)$. The fiber comparisons below express direction vectors as linear combinations of endpoint and derivative vectors; distinct coefficients lead naturally to independent radii.
We prove a stronger upper estimate allowing each label $z$ in a finite set $E$ to supply $s$ vectors $V_i(z)$ in $\R^n$. They may be zero, repeated, or linearly dependent. The model is
\begin{equation}\label{group}
 \M_E f(x)=\sup_{z\in E,\ r_i>0}
 \int_{[-1,1]^s}\left|f\left(x-\sum_{i=1}^s r_i t_i V_i(z)\right)\right|
 \frac{\dd t}{2^s}.
\end{equation}
The vectors depend on the same label but their radii are independent. For a single label, successive one-dimensional Hardy--Littlewood majorants along the fixed directions bound its $L^2$ norm by $C^s$, regardless of the angles. Zero vectors contribute an identity operation.
 
\begin{theorem}\label{groups}
Suppose the label space and the graph of all the $V_i$ are semialgebraic, parameter dimension at most $k$, complexity $D$. For $\#E\leq N$,
\[
 \norm{\M_E}_{2\to2}\leq C_{n,s,k}D^{C_{n,s,k}}\Phi_k(N).
\]
\end{theorem}

\medskip\noindent\textbf{Smooth reduction.} Choose an even $\varphi\in C_c^\infty([-1,1])$ whose inverse Fourier transform is nonnegative and bounded below by a positive constant on $[-1,1]$, with $\varphi(0)=1$. Such a function is obtained by autocorrelating a sufficiently small smooth nonnegative even bump and normalizing: the inverse transform is the square of a continuous function nonvanishing on that interval by the positive real part of its Fourier integral. We use the smooth linear operator $A_{z,\mathbf r}$ with multiplier $\prod_i\varphi(r_i\xi\cdot V_i(z))$. Positivity of the inverse transform bounds \eqref{group} by a constant times the maximal smooth averages applied to $|f|$. Conversely the inverse transform is rapidly decaying. For each formal integration variable split into $|t|\leq1$ and annuli $2^{j-1}<|t|\leq2^j$. The corresponding kernel contribution is bounded by a summable coefficient times the average with each radius enlarged by its factor $2^j$. Taking products proves that the absolute maximum of smooth averages is bounded by $C_s\M_E$. All formulas can first be considered on Schwartz input with positive rational radii. Continuous dependence of the integrals on radii then recovers all positive radii there. For general inputs, the finite-label single-direction bounds and approximation in $L^2$ extend these sublinear maps; Fubini along the finitely many directions (or the linear images of parameter boxes) gives local integrability in the integration variables for almost all output points, so the hard-box integrals are continuous in positive radii on compact radius blocks. This identifies the extension with the pointwise supremum.
 
\begin{lemma}\label{substitute}
Suppose each $V_i(z)=\sum_{a=1}^{b_i}c_{ia}(z)W_{ia}(z)$, with fixed bounded lengths $b_i$. Let $B\geq1$ and suppose on a good frequency set
\[
 |c_{ia}(z)\xi\cdot W_{ia}(z)|\leq B|\xi\cdot V_i(z)|
 \quad\text{for all }i,a .
\]
There is a linear operator $L_{z,\mathbf r}$ equal to $A_{z,\mathbf r}$ on the good set for every radius vector, and
\[
 \sup_{z,\mathbf r}|L_{z,\mathbf r}g|
 \leq C B^C \M_{W(E)}g .
\]
The latter uses the flattened list of all $W_{ia}(z)$ with independent radii and the same label.
If a fixed bounded number of expansions is allowed and at least one works at each good frequency, one can use the concatenated vector group and obtain the same type of bound.
\end{lemma}
\begin{proof}
Take $\psi\in C_c^\infty([-2,2])$ equal to one on $[-1,1]$. Define the new multiplier by
\[
 \prod_i\varphi(r_i\xi\cdot V_i)\prod_{i,a}
 \psi(B^{-1}r_i c_{ia}\xi\cdot W_{ia}).
\]
When the first product is nonzero on the good set, all the extra factors equal one. When it is zero, both operators vanish. Thus equality holds on the good set at each fixed radius vector. In formal coordinates $y_{ia}=r_ic_{ia}\xi\cdot W_{ia}$ the multiplier is
\[
 F(y)=\prod_i\varphi\Big(\sum_a y_{ia}\Big)
       \prod_{i,a}\psi(y_{ia}/B).
\]
Its support lies in a box of side $4B$, and all derivatives up to any fixed finite order are bounded by constants times a fixed power of $B$. Integrating by parts twice in any selected subset of coordinates (or using one factor $(1-\partial_{y_{ia}}^2)$ per coordinate) shows
$|\check F(t)|\leq CB^C\prod_{ia}(1+|t_{ia}|)^{-2}$. Push this kernel forward by the linear map with vectors $r_ic_{ia}W_{ia}$. The same product annuli summation as above bounds its absolute convolution by the claimed model. Negative coefficients are absorbed by the symmetry of the positive averages. If a coefficient vanishes, its coordinate acts as the identity. On Schwartz functions the corresponding positive-radius average converges to the identity as its radius tends to zero, by continuity and bounded convergence, also when several such coordinates vanish. Thus the bound for independently positive radii still holds; the single-label bounds and density extend the resulting operator inequality to $L^2$.
 
For finitely many candidate expansions indexed by $\sigma$, let $Q_\sigma$ be the extra cutoff product in that expansion. Use the multiplier $A_{z,\mathbf r}(1-\prod_\sigma(1-Q_\sigma))$. On any good frequency with at least one valid expansion, one factor $1-Q_\sigma$ vanishes whenever $A_{z,\mathbf r}$ is nonzero. Expand the finite product into sums over nonempty subsets. In each term substitute one chosen expansion for the original vectors inside the smooth multiplier, and retain all cutoffs in the term. The same formal-coordinate kernel estimate applies to each term with all its variables. The number of terms and variables is bounded in terms of the fixed parameters, proving the conclusion.
\end{proof}
\section{Semialgebraic preparation and fiber derivatives}
\medskip\noindent\textbf{Cylindrical decomposition and algebraic complexity.}
We use cylindrical algebraic decomposition and quantifier elimination in fixed dimensions \cite{basu}. In the form needed here their bounds on the number of cells, description complexity and degrees of functions defined by selected real roots are $D^{O(1)}$. A fixed number of successive such operations retains that form. On each cell the free coordinates parametrize an open semialgebraic set of the corresponding dimension, with the remaining coordinates determined by ordered roots. We may take the root functions analytic after refinement: for a multiple root of multiplicity $j$ use the $(j-1)$-st derivative in the dependent variable as the defining equation, and separate the pieces where its next derivative does not vanish. The implicit function theorem applied successively in the dependent coordinates then gives analyticity. If an equation is identically zero in a fiber, use a nonidentically-zero root equation for that graph. Derivatives of bounded fixed order, endpoint limits, root selection, signs and comparisons of root functions are semialgebraic by fixed-variable quantifier elimination. When a root index is needed, use the root graphs in a cylindrical decomposition, whose number is polynomially bounded, rather than an unbounded list of quantified variables. Thus all the subsequent preparations can be performed simultaneously in the remaining free coordinates, and each exceptional cell of smaller dimension is dealt with separately.

For an algebraic carrier of total complex projective degree at most $D$, the polynomial bounds on degrees and the number of defining equations can be obtained by separating exterior points. For each irreducible component $Y$ of dimension $a$ and any point $x\notin Y$, choose a projective linear subspace through $x$ of codimension $a+1$ disjoint from $Y$ (general position guarantees this). Project from a hyperplane in that subspace not containing $x$ to $\mathbb P^{a+1}$. This projection has no base point on $Y$ and has finite fibers on $Y$: a positive-dimensional fiber in a projective linear space must meet the projection center, a hyperplane therein. Its image is a hypersurface of degree no larger than $\deg Y$, as can be seen by pulling back a generic linear section and counting intersection points. Its equation pulls back to a homogeneous polynomial vanishing on $Y$ but nonzero at $x$. For a hypersurface already in its ambient space use its equation directly. For a union multiply the equations so obtained for the individual components. This gives a separating homogeneous polynomial of degree at most $D$ for every exterior point. Taking a basis of the homogeneous polynomials of each degree at most $D$ vanishing on the carrier gives a set-theoretic description. In $n$ homogeneous coordinates the number is at most $\sum_{m=1}^D\binom{n-1+m}{n-1}=D^{O(1)}$; more generally the same counting formula applies with the fixed ambient number of coordinates. For a real point, $P(x)=0$ for a complex homogeneous polynomial is equivalent to $\Re P(x)=\Im P(x)=0$, at most doubling the number of real equations while preserving degrees. Affine charts and the semialgebraic sign restrictions then give the complexity bound used in this paper.

\begin{lemma}[Branch count]\label{branchlemma}
The following is a consequence of Barone--Basu \cite[Theorem 1.1]{baronebasu}:
\begin{equation}\label{branches}
 \#\pi_0(Y\setminus Z(P))\leq D^{O(1)}L^a
\end{equation}
for a semialgebraic set $Y$ of dimension at most $a$ and complexity $D$, and a polynomial $P$ of degree $L\geq1$.
\end{lemma}
\begin{proof}
To separate the dependence on the two complexity parameters, first partition $Y$ with complexity depending only on $D$. In each cell express each dependent coordinate by its simple-root equation as above and let $J$ be the product of the nonzero triangular dependent-coordinate derivatives. Introduce one extra coordinate $u$ with equation $uJ=1$. These algebraic equations define a real algebraic set of dimension at most the number of free coordinates, since the dependent-coordinate Jacobian is nonsingular and $u$ is determined. The lifted prepared cell is specified by sign conditions of complexity $D^{O(1)}$. The branch-count theorem with the sign family enlarged by $P$ gives, in dimension at most $a$, a bound of the form $D^{O(1)}\max(D^{O(1)},L)^a$, which is at most $D^{O(1)}L^a$. A full-dimensional cell can use the entire ambient space as the defining algebraic set. Projection of the lifted graph and recombination of finitely many cells cannot increase the sum of the component counts. This proves \eqref{branches}; it also holds when both input and parameter graph coordinates are retained.
\end{proof}
\medskip\noindent\textbf{Normalized fiber derivative chains.}

On a prepared parameter cell of dimension $k\geq1$, write the free coordinates as $(y,t)$, where $y$ has $k-1$ coordinates and $t$ lies in an open interval $J_y$. These intervals may be made bounded by the coordinate change $t\mapsto t/\sqrt{1+t^2}$ and refinement. Fix one nonzero vector function $V(y,t)$. Select a component of greatest magnitude and divide by that signed component, obtaining $X_0$ with that component equal to $1$. The positive radius maximum is unchanged by this normalization, and the fixed smooth averaging function is even, so its set of radii is unchanged as well. Partition to handle zeros of $V$ (the zero directions are omitted). Now recursively, if $X_j'$ is not identically zero, select a component of greatest derivative magnitude, put $w_{j+1}$ equal to its absolute magnitude, and $X_{j+1}=X_j'/w_{j+1}$. Primes refer to $t$. After refining, on each interval the choices and signs are fixed, the functions are analytic, and $w_{j+1}>0$. We obtain
\begin{equation}\label{chain}
 X_j'=w_{j+1}X_{j+1}\ (0\leq j<b),\qquad X_b'=0,\qquad b<n.
\end{equation}
Indeed each normalized column has a distinguished component identically $1$ or $-1$, which is identically zero in all subsequent columns; hence the process terminates after at most $n$ columns. Every column has norm at most $\sqrt n$ and the integral of $w_{j+1}$ over the whole interval is at most two, since it equals the absolute derivative of the corresponding bounded monotone component of $X_j$. By integrating \eqref{chain}, each column has a continuous extension to the finite endpoints, still semialgebraic as a limit. At every endpoint and interior point the columns are linearly independent, by the triangular distinguished-component pattern. This can be done simultaneously for a fixed finite set of vector functions with the same polynomial complexity bound $D^{O(1)}$.

For a fixed fiber, $X_b$ is a constant nonzero vector: a distinguished component is $1$ or $-1$. Consequently $h_b(t)=\xi\cdot X_b(t)$ is a nonzero constant whenever $\xi\notin X_b^\perp$. The functions $h_j$ satisfy $h_j'=w_{j+1}h_{j+1}$. Rolle's theorem inductively bounds the number of distinct zeros of $h_j$ by $b-j$: $m$ distinct zeros would produce at least $m-1$ derivative zeros. The same bound holds on each open subinterval. For finitely many fibers the union of excluded frequency hyperplanes has measure zero. On an entire prepared graph, the zero set of any $\xi\cdot X_j$ has dimension at most $k-1$ for almost every $\xi$: each nonzero $X_j(y,t)$ has a frequency hyperplane of measure zero, Fubini gives parameter measure zero for almost every $\xi$, and a semialgebraic subset of an open $k$-dimensional parameter cell of measure zero has dimension strictly less than $k$.

\section{The logarithmic bound on curves}
We combine the derivative chain \eqref{chain} and Lemma~\ref{substitute} to establish the curve bound in Theorem~\ref{groups}.
Consider first a single interval of the construction, with one chain \eqref{chain}; extend the argument simultaneously to the $s$ chains. For a subinterval $[a,c]$ suppose none of the scalar functions $h_j$ has a zero in its open interior. Set $e_b=a$. For $j<b$, take $e_j=a$ if $h_j,h_{j+1}$ have the same sign inside the interval, and $e_j=c$ if their signs differ. Then
\[
 X_j(t)=X_j(e_j)+\int_{e_j}^t w_{j+1}(u)X_{j+1}(u)\dd u.
\]
Because the signs of the scalar functions do not change and because the choice of endpoint makes $|h_j|$ increase away from that endpoint, the scalar integral gives the exact positive decomposition
\[
 |h_j(t)|=|h_j(e_j)|+
 \int_{\min(e_j,t)}^{\max(e_j,t)}
 w_{j+1}(u)|h_{j+1}(u)|\dd u .
\]
The formula also holds at endpoints by continuity. Substitute the vector identities successively and write
$X_0(t)=\sum_{j=0}^b\lambda_j(t)X_j(e_j)$, where $\lambda_0=1$ and the other coefficients are oriented repeated integrals of the positive weights. Every orientation sign at a given nesting level is fixed throughout the interval. Applying the last scalar absolute-value identity successively inside the integrals therefore shows
\begin{equation}\label{exact}
 \sum_{j=0}^b|\lambda_j(t)\xi\cdot X_j(e_j)|=|\xi\cdot X_0(t)|.
\end{equation}
Crucially the candidate coefficients and endpoint vectors for each choice depend only on $t$ and the choice of endpoints, not on the particular frequency. The total number of endpoint choices for the fixed number of chains is at most $2^{ns}$.

For a closed subinterval $I$, let $\mathcal B_I$ be the frequency set for which one of the scalar functions in these chains has an interior zero, including the null exceptional sets just discussed. Write $\Pi_I$ for the orthogonal Fourier restriction to this set. By \eqref{exact} and Lemma~\ref{substitute} with finite alternative expansions and $B=1$, there exist linear low-frequency operators $L_{I,t,\mathbf r}$ with
\begin{equation}\label{curveid}
 (A_{t,\mathbf r}-L_{I,t,\mathbf r})(1-\Pi_I)=0,\qquad
 \left\|\sup_{t\in E\cap I,\mathbf r}|L_{I,t,\mathbf r}g|\right\|_2
 \leq C_{n,s}\norm g_2.
\end{equation}
The second inequality uses only the fixed concatenated endpoint vectors, so the label count does not enter. For any family of intervals with disjoint interiors, the zero count gives the actual Fourier overlap and hence
\begin{equation}\label{curveoverlap}
 \sum_I\norm{\Pi_I g}_2^2\leq C_{n,s}\norm g_2^2.
\end{equation}

Order the finite labels by their parameter and split them into two consecutive groups with counts differing by at most one, recursively until singleton groups are reached. Each group is assigned the closed interval between its extreme parameters. Equal parameters may be merged, since in the current graph they give the same original directions. At singleton intervals set $\Pi_I=0$ and $L_{I,t,\mathbf r}=A_{t,\mathbf r}$. Let the parent input of the root be $f$ and set $g_I=\Pi_I g_{\mathrm{par}(I)}$, $u_I=(1-\Pi_I)g_{\mathrm{par}(I)}$. For any fixed label and fixed radius vector, apply \eqref{curveid} along its successive ancestors:
\[
 A_{t,\mathbf r}f=\sum_{I\text{ on the label's path}}L_{I,t,\mathbf r}u_I .
\]
The same radius vector occurs throughout this identity. Ancestor Fourier projections commute. The Fourier magnitude of each $g_I$ is bounded by $|\widehat{\Pi_I f}|$, so \eqref{curveoverlap} gives a uniform square sum on each depth. The $u_I$ square sum is also bounded uniformly, since each parent is used at most twice and $1-\Pi_I$ is contractive. At a fixed depth the maximum over groups is bounded by the square sum of the within-group maxima, to which \eqref{curveid} applies. Sum over at most $1+\lceil\log_2 N\rceil$ depths using the triangle inequality. This proves
\[
 \norm{\M_E}_{2\to2}\leq C_{n,s}\log(2+N).
\]
A general one-dimensional semialgebraic graph is a union of at most $D^{O(1)}$ prepared intervals and single points. Taking the square sum over them adds at most the square root of that count, proving Theorem~\ref{groups} when $k=1$. For $k=0$ there are at most $D^{O(1)}$ points, and the same square-sum argument with the single-label bound proves the assertion.

\section{Relative derivative preparation}
The higher-dimensional comparison needs just one nearby marked point in a fiber, rather than both endpoints. We establish two quantitative one-variable estimates, uniform in the fixed-dimensional semialgebraic parameters.

\begin{lemma}\label{logder}
A nonzero semialgebraic function $g$ on an interval of complexity $D$ admits a refinement into $D^{O(1)}$ intervals on each of which it is analytic and nonvanishing (or identically zero on separate pieces) and
\[
 |g'(t)/g(t)|\leq D^{O(1)}\dist(t,\partial J)^{-1}.
\]
For unbounded intervals split at zero if necessary, and use the distance to the finite endpoint.
\end{lemma}
\begin{proof}
On an analytic root graph write $P(t,g(t))=0$ with $P(t,Y)=\sum_j p_j(t)Y^j$ of degree at most $M=D^{O(1)}$. For fixed parameters discard zero coefficient polynomials, split at the real parts of all complex roots of the others, and further split so $g'/g$ has constant sign and is monotone. The latter partition exists by semialgebraic monotonicity and has polynomial complexity by fixed-variable elimination; complex roots are specified by their two real components. Refine at the real zeros of $g$ as well. Fix $t$ in one interval and put $d=\dist(t,\partial J)$. For any $s$ with $|s-t|\leq d/(10(M+1))$, each complex root $z$ of a nonzero coefficient has $|t-z|\geq d$. Thus each factor of that coefficient changes by a ratio between $1-1/(10(M+1))$ and $1+1/(10(M+1))$ in modulus. Multiplying at most $M$ factors gives $1/2\leq|p_j(s)/p_j(t)|\leq2$.
 
At each $s$, the largest nonzero term in the equation must be accompanied by a term of magnitude at least $1/(M+1)$ times its own, because their sum vanishes. Therefore $\log|g(s)|$ lies in the union of at most $(M+1)^2$ intervals, each centered at
$(\log|p_j(t)|-\log|p_i(t)|)/(i-j)$ for some distinct indices, and with half-width at most $\log(4(M+1))$. This follows by dividing the two competing term magnitudes, using the coefficient comparison and taking logarithms. By continuity the range on this $s$ interval is itself an interval inside that union; its length is at most the sum of the lengths of the covering intervals. Its oscillation is thus at most $2(M+1)^2\log(4(M+1))$. On at least one side of $t$, monotonicity and constant sign of $g'/g$ ensure that its absolute value is no smaller than at $t$. Integrating there for length $d/(10(M+1))$ bounds $|g'(t)/g(t)|$ by the oscillation divided by the length, proving the stated estimate. All operations have polynomial complexity also when the coefficients carry the fixed-dimensional parameters.
\end{proof}

\begin{lemma}\label{translation}
Fix an interval $J=(l,r)$ and let $d(t)=\min(t-l,r-t)$. For any analytic semialgebraic function $G$ on $J$ or a subinterval of it, there are $D^{O(1)}$ real constants $c$ such that at each point some constant satisfies
\[
 |G(t)-c|\leq D^{O(1)}d(t)|G'(t)|.
\]
The choices can be made by semialgebraic formulas, with constants allowed to depend on the fixed fiber parameters but not on $t$.
\end{lemma}
\begin{proof}
Include the values at isolated derivative zeros and values of constant intervals. Partition the remaining intervals so that $G$ is strictly monotone with a nonzero derivative, hence invertible. On each inverse graph with variable $z$ apply Lemma~\ref{logder} separately to
$g_1(z)=G^{-1}(z)-l$ and $g_2(z)=r-G^{-1}(z)$. List all finite endpoints of the resulting subintervals as candidate constants. Since $|(G^{-1})'(z)|=1/|G'(t)|$, the first derivative estimate gives
$\dist(z,\partial J_z)\leq D^{O(1)}(t-l)|G'(t)|$, where $J_z$ is the interval containing $z$. The second gives the same bound with $r-t$. Choose the nearer original endpoint and then the finite endpoint of the corresponding inverse interval attaining its distance. If $z$ is a listed cut point, choose it itself. This proves the claimed inequality, and the finite candidates and their selection conditions are semialgebraic. The original endpoints $l,r$ were retained also for a subinterval, as required.
\end{proof}
\section{One marker for the low-dimensional comparison}
Apply Lemma~\ref{logder} to all positive weights of all chains and partition so each interval $J=(l,r)$ satisfies
\[
 |w_j'(t)/w_j(t)|\leq K/d(t),\qquad K=D^{O(1)}\geq1,
 \quad d(t)=\dist(t,\partial J).
\]
Take $\theta=(20K)^{-1}$. Give a point $t\in J$ a marked point $e\in\overline J$ with $0<\rho=|e-t|\leq d(t)$. The next lemma enables descent using one nearby marker and keeps the number of comparison families linear in the sample size.

\begin{lemma}\label{marker}
For every such $(y,t,e)$, there exists an expansion of each original normalized vector
\[
 X_{i,0}(y,t)=\sum_a c_{ia}(y,t,e)W_{ia}(y,e)
\]
whose vectors depend only on $(y,e)$ and whose formulas come from at most $D^{O(1)}$ semialgebraic choices of complexity $D^{O(1)}$. On frequencies $\xi$ for which each $|\xi\cdot X_{i,0}(y,\cdot)|$ is monotone on $(t-\rho,t+\rho)$, one has
\[
 |c_{ia}(y,t,e)\xi\cdot W_{ia}(y,e)|
 \leq D^{O(1)}|\xi\cdot X_{i,0}(y,t)|.
\]
The choice of formula does not depend on the tested frequency.
\end{lemma}
\begin{proof}
Suppress the chain index and the other coordinates. Put $\Delta=\min(\rho,\theta d(t))$ and
$T_j=\Delta^j\prod_{\nu=1}^j w_\nu(t)$, $T_0=1$.
For $|s-t|\leq\Delta$, the distance to the interval boundary is at least $(1-\theta)d(t)$, so integrating the log-derivative bound yields $w_j(s)\asymp w_j(t)$ with absolute constants. We claim
\begin{equation}\label{scalarbounds}
 \sup_{|s-t|\leq\Delta}|h_j(s)|\leq C_n |h_0(t)|/T_j.
\end{equation}
The assumed monotonicity of $|h_0|$ gives one of the two half-intervals of length $\Delta$ on which $|h_0|\leq|h_0(t)|$. Take $2^b$ equally spaced interior points there (if $b=0$, the constant function case is immediate). Pair consecutive points without overlap. Since successive values of $h_0$ have difference at most $2|h_0(t)|$ and distances at least a fixed multiple of $\Delta$, the mean value theorem and $h_0'=w_1h_1$ give one point in each paired interval at which $|h_1|\leq C_n |h_0(t)|/T_1$. The new points have mutual distances at least a fixed multiple of $\Delta$, because the paired intervals are separated by the original point spacings. Repeat the same argument for $h_j'=w_{j+1}h_{j+1}$; after $b$ iterations each order has at least one interior point with the asserted bound. The last function $h_b$ is constant. Inducting downward, integrate each derivative equation from its bounded point to any point in the full interval of radius $\Delta$. The extra term is bounded by
$2\Delta C w_{j+1}(t)C_n |h_0(t)|/T_{j+1}=C_n'|h_0(t)|/T_j$.
This proves \eqref{scalarbounds}.

\medskip\noindent\emph{Case 1: $\rho\leq\theta d(t)$ (near marker).}
Choose the basis $X_j(e)$. Integrating \eqref{chain} repeatedly from $e$ gives
$X_0(t)=\sum_j c_j(t,e)X_j(e)$ with $|c_j|\leq C_n T_j$; the bound is the product of the upper weight estimates times the $j$-fold integration volume, since $\Delta=\rho$. The vectors are independent, so the coefficients can equivalently be obtained by solving a linear system with semialgebraic entries; this gives semialgebraicity directly from linear algebra. Multiply the coefficient bound by \eqref{scalarbounds} at $s=e$ to get the conclusion.

\medskip\noindent\emph{Case 2: $\rho>\theta d(t)$ (far marker).}
Put $S_j=d(t)^j\prod_{\nu=1}^j w_\nu(t)$. Then $\Delta=\theta d(t)$, and \eqref{scalarbounds} implies $S_j |h_j(t)|\leq D^{O(1)}|h_0(t)|$ for all $j$. In this case we construct a finite family of fixed bases (constant in $t$) on additional prepared subintervals, while retaining the original endpoints $l,r$ in $d(t)$. By backward induction write
\[
 X_j(t)=\sum_a A_a(t)U_a,\qquad
 S_j|A_a(t)\xi\cdot U_a|\leq D^{O(1)}|h_0(t)|\quad\text{for all $a$}.
\]
At $j=b$ use the constant terminal vector. Maintain as an induction invariant that the fixed basis at level $j+1$ consists of linear combinations of values of columns $X_{j+1},\ldots,X_b$ in the prepared interval; in particular each of these fixed vectors has every distinguished component of an earlier column equal to zero. Suppose the expansion is obtained at order $j+1$ on a subinterval, with independent fixed vectors $U_a$. Since $X_j'=w_{j+1}\sum_a A_a U_a$, integration from a fixed interior point $t_*$ gives
\[
 X_j(t)-X_j(t_*)=\sum_a\left(\int_{t_*}^t w_{j+1}(u)A_a(u)\dd u\right)U_a.
\]
Write the coefficients as $G_a(t)$. These coefficients are semialgebraic by solving the linear equations; independence gives $G_a'=w_{j+1}A_a$. Apply Lemma~\ref{translation} to these coefficients. On further subintervals there are fixed constants $c_a$ such that
\[
 |G_a(t)-c_a|\leq D^{O(1)}d(t)w_{j+1}(t)|A_a(t)|.
\]
Now express
\[
 X_j(t)=\left(X_j(t_*)+\sum_a c_aU_a\right)
        +\sum_a(G_a(t)-c_a)U_a .
\]
The new coefficients of the old vectors satisfy the required inequality, since $S_{j+1}=S_jd(t)w_{j+1}(t)$. The new constant vector does also, by subtracting these bounded terms from $S_jh_j(t)$ and using the triangle inequality. The new vector is a sum of a value of $X_j$ and a linear combination of the higher-order basis vectors. Its distinguished component at order $j$ is $\pm1$ while those of the old basis are zero by the induction invariant; thus independence and the invariant are maintained. This closes the backward induction. Base points can be chosen as subinterval midpoints, and each constant, root, coefficient and subinterval is selected by semialgebraic formulas with fixed numbers of variables. Any isolated point in these refinements uses its own fiber jet, a graph over $y$. Only a fixed number of refinement steps is used, and each produces polynomially many pieces of polynomial complexity. Thus the far case also has the required finite collection of formulas, independent of $e$ in that case, and the assertions follow for all chains together.
\end{proof}

In particular, if $e$ is specified by one among $H$ semialgebraic marker functions of uniformly bounded polynomial complexity, the comparison vectors in Lemma~\ref{marker} use at most $D^{O(1)}(1+H)$ families parametrized by $y$ alone. The selection rule for which marker is nearest may involve all $H$ candidates, but only the chosen function enters the actual comparison family. We use the lower-dimensional estimate on a finite subset of that function's whole semialgebraic domain, so each lower-dimensional comparison family retains complexity independent of $H$.

\section{Sampling from the input spectrum}\label{sec:sampling}
Consider one $k$-dimensional prepared cell with finite labels $z=(y,t)$, where $k\geq2$. For a nonzero input $f$ use Plancherel normalization and define the probability measure $\dd\mu(\xi)=|\widehat f(\xi)|^2\dd\xi/\norm f_2^2$. For a frequency $\eta$, mark all interior zeros of $\eta\cdot X_{i,0}(y,t)$ and of $\eta\cdot X_{i,1}(y,t)$ when the first derivative column exists. For each of the fixed finitely many fibers involved, there are at most a fixed number of such zeros outside a null set, by Rolle's bound. For fixed $\eta$ each ordered root function is semialgebraic of complexity $D^{O(1)}$. Except on a null set of sample frequencies, no marked point coincides with a given finite label, since each pertinent vector at that label is nonzero. We exclude exceptional fibers from the marker functions.

Take a sample $R$ of $r$ independent frequencies, including both endpoints of each prepared interval as permanent sentinels. At each label choose the nearest marked point or sentinel $e_R(z)$, at distance $\rho_R(z)>0$. Its distance does not exceed $d(t)$. On a tested frequency $\xi$ define $\mathcal B_R(z)$ to be the event that there is a mark from $\xi$ strictly within distance $\rho_R(z)$ of $t$. Outside this event each $\xi\cdot X_{i,0}$ and its derivative have constant sign on that open interval, outside a null set of degenerate frequencies. Thus their absolute values are monotone there. Lemmas~\ref{marker} and \ref{substitute} yield a comparison multiplier $L^R_{z,\mathbf r}$ such that
\begin{equation}\label{sampleid}
 (A_{z,\mathbf r}-L^R_{z,\mathbf r})(1-\Pi_{\mathcal B_R(z)})=0 .
\end{equation}
Here $\Pi_B$ is the orthogonal Fourier projection onto a measurable frequency set $B$.

Group labels according to which sample frequency, which of its root functions or sentinel, and which prepared formula is used. There are at most $D^{O(1)}(r+1)$ groups, each comparison family a graph over $y$ of dimension at most $k-1$ and complexity $D^{O(1)}$ independent of $r$. If two labels have the same $y$ in one group, the comparison vectors coincide; any differences of coefficients are absorbed by the free radius maximum. Let $N_a$ denote the number of original labels in a nonempty group, $\sum_a N_a=N$. Taking a square sum over comparison groups and applying Lemma~\ref{substitute} gives
\begin{equation}\label{groupcost}
 \left\|\sup_{z,\mathbf r}|L^R_{z,\mathbf r}f|\right\|_2^2\leq
 D^{O(1)}\sum_a\norm{\M_{W_a(E_a)}}_{2\to2}^2\norm f_2^2 .
\end{equation}
For a single label the same lemma and the fixed-vector bound, combined with \eqref{sampleid}, show
\[
 \left\|\sup_{\mathbf r}|(A_{z,\mathbf r}-L^R_{z,\mathbf r})f|\right\|_2^2
 \leq D^{O(1)}\mu(\mathcal B_R(z))\norm f_2^2.
\]
By exchangeability,
\begin{equation}\label{minprob}
 \E_R\mu(\mathcal B_R(z))\leq (r+1)^{-1}.
\end{equation}
For proof, append a fresh independent frequency. Each frequency gives its nearest marked distance from the fixed parameter, interpreted as infinity when there is no mark. For the fresh frequency to have a mark in $\mathcal B_R(z)$, its distance must be strictly smaller than all $r$ original distances and the permanent sentinel distance. Among $r+1$ exchangeable distances the probability of a prescribed one being the unique smallest is at most $1/(r+1)$, including ties. This establishes \eqref{minprob}. Taking maxima and squared norms for each sample, then expectation, yields the following quantitative descent.
\begin{proposition}[Sampling descent]\label{samplingprop}
Under the hypotheses of this section,

\begin{equation}\label{descent}
 \frac{\norm{\sup_{z,\mathbf r}|A_{z,\mathbf r}f|}_2^2}{\norm f_2^2}
 \leq D^{O(1)}\left(\E_R\sum_a\norm{\M_{W_a(E_a)}}_{2\to2}^2+
 \frac N{r+1}\right).
\end{equation}
All norms on the right are computed for the actual finite comparison families; the left is independent of the sample.
\end{proposition}
The bound is obtained from the squared triangle inequality, \eqref{groupcost} and \eqref{minprob}, by summing the individual error estimates over the $N$ labels before averaging.

Let $\mathcal A$ be the set of nonempty comparison groups. If the assertion at dimension $k-1\geq2$ is known, concavity of the exponent $(k-2)/(k-1)$ gives
\[
 \sum_a N_a^{(k-2)/(k-1)}
 \leq (\#\mathcal A)^{1/(k-1)}N^{(k-2)/(k-1)}.
\]
Thus \eqref{descent} bounds the squared operator norm by
\[
 D^{O(1)}\left((r+1)^{1/(k-1)}N^{(k-2)/(k-1)}+N/(r+1)\right).
\]
Taking $r=\lceil N^{1/k}\rceil$ gives $D^{O(1)}N^{(k-1)/k}$. The comparison families flatten a bounded multiple of the original number of vectors, and the induction passes through only a fixed number of dimensions. Hence the constants remain polynomial in the original complexity. It remains to supply the sharp two-dimensional estimate, since inserting the one-dimensional logarithm into \eqref{descent} directly would not give the sharp power.
\section{Two-dimensional sampling without a logarithmic loss}
The segments used here are the intervals between consecutive sampled marks on each fiber; a conflict records a fresh object inserting a mark into such an interval.
The two-dimensional parameter cell has a real first coordinate $y$. Arrange the distinct first coordinates of the finite labels into ordered columns. Each frequency sample gives in each column at most a fixed number of labeled marks; their appearance and relative order can change along the columns only $D^{O(1)}$ times for a fixed pair of marks. This follows from the fixed-variable semialgebraic descriptions: comparisons between any two selected marker functions are a Boolean combination of a polynomial number of intervals and points on the real line. Repeated heights among distinct labels are ordered by attaching independent continuous priority variables to each sampled object, then internal labels. Permanent sentinels at the ends are retained in every sample. This tie-breaking rule applies without a generic-position assumption.

We give the counting statement abstractly. An object leaves up to $B$ marks with internal indices in each column; each indexed mark changes its existence at most $B$ times, and for any two indexed marks their relative order and equality when both are present change at most $B$ times (enlarge $B$ to incorporate the sentinel comparisons). An adjacent segment $C$ of a sample $R$ is a maximal consecutive string of columns on which the same two ordered mark labels are adjacent. Count zero-length height gaps as well. Let $p_C$ be the probability that a fresh independent object leaves at least one mark between its two endpoints somewhere in this column string, using the full order including priorities.

\begin{lemma}\label{conflict}
For $r$ independent sampled objects, the number of adjacent segments is at most $B^{O(1)}(1+r)^2$. For any real $b>0$,
\[
 \E_R\sum_C p_C^b\leq C_b B^{O(1)}r^{2-b}.
\]
When $r$ fresh independent objects are added, let $J_C$ count the new adjacent segments within the old gap and old column string, truncated at its ends. Then
\[
 \E\sum_C J_Cp_C^b\leq C_b B^{O(1)}r^{2-b}.
\]
\end{lemma}
\begin{proof}
The first column contributes $O(1+Br)$ adjacent pairs. On going to the next column, delete disappearing marks, change the order of the persistent marks by adjacent swaps, and insert new marks. The number of swaps needed is exactly their inversion count, and one insertion, deletion or adjacent swap creates only a bounded number of new adjacency pairs. The total number of changes of existence over all columns is $O(B^2r)$ by the hypotheses, and the summed inversion count is $O(B^3r^2)$ because each of the $O(B^2r^2)$ mark pairs changes its relative order at most $B$ times while present. Thus the total number of started maximal adjacent strings satisfies the claimed bound.
 
For each fixed realization and each old segment $C$, at most four objects witness that its maximal string remains exactly the same in any subsample retaining them. Retain the objects containing the two endpoint marks, disregarding a sentinel as it is permanent. At a neighboring column just outside the left end of the string, if both endpoint marks exist in unchanged order but are no longer adjacent, also retain an object containing one intervening mark. Do the corresponding operation at the right end. If an endpoint disappears, their order reverses, or that column lies beyond the whole column list, no extra witness is needed there. Within the original string the endpoint marks were adjacent and remain so under deletion. At each neighboring column outside the string the retained witness, absent endpoint or reversed order prevents any extension. Thus four objects suffice in each case.

For $r\geq16$, choose a uniform subset of $\lfloor r/2\rfloor$ of the $r$ objects, call it $R_0$, and let $R_1$ be its complement. For $w\leq4$ prescribed witnesses and $m=\lfloor r/2\rfloor$, the probability that all are retained is
\[
 \frac{\binom{r-w}{m-w}}{\binom rm}=\prod_{j=0}^{w-1}\frac{m-j}{r-j}
 \geq\left(\frac{\lfloor r/2\rfloor-3}{r}\right)^4\geq4^{-4}
 \quad(r\geq16).
\]
The empty product is one. Every retained segment occurs exactly as a segment in $R_0$, and all of $R_1$ have no insertion into that interval string. Distinct original retained segments give distinct segments of $R_0$. Since the priority variables and objects were independent across labels, the randomly selected half and its complement have the same joint law as independent samples of their respective sizes. Accordingly
\[
 \E_R\sum_C p_C^b\leq
 C\E_{R_0}\sum_{C\text{ in }R_0}p_C^b(1-p_C)^{|R_1|}.
\]
The function $p^b(1-p)^m$ is bounded by $C_b(1+m)^{-b}$ for $0\leq p\leq1$, for instance by $(1-p)^m\leq e^{-mp}$ and maximizing $p^be^{-mp}$. The segment count just established gives the second assertion. Smaller $r$ follow from the count and $p_C\leq1$ with adjusted constants.

On a fixed old segment $C$, consider only the new objects that insert at least once therein; let their number be $K_C$. Restricting each such object's indexed marks to those in the gap of the two old endpoint functions introduces only $B^{O(1)}$ additional changes of existence and order. Indeed comparisons with each of the two old functions have the same bound, and the column string is truncated only at its own ends. The deterministic segment count now gives $J_C\leq B^{O(1)}(1+K_C)^2$. Conditional on $R$, $K_C$ is binomial with parameters $r,p_C$. Its first two moments yield $\E[(1+K_C)^2\mid R]\leq C(1+rp_C)^2$. Therefore
\[
 \E\sum_C J_C p_C^b\leq B^{O(1)}\E_R\sum_C
 (p_C^b+2rp_C^{b+1}+r^2p_C^{b+2})\leq C_b B^{O(1)}r^{2-b},
\]
using the proved moment estimate separately for $b,b+1,b+2$.
\end{proof}

\begin{proposition}\label{two}
Theorem~\ref{groups} holds for $k=2$ with upper constant $D^{O(1)}N^{1/4}$.
\end{proposition}
\begin{proof}
Use one independent sample sequence, with its initial segments of lengths $1,2,4,\ldots,2^J$, where $2^J\asymp\sqrt N$ (small values are absorbed into the implicit constant). At each such sample size choose the nearest marker to each original label as in Section~\ref{sec:sampling}, using the fixed priority order when heights coincide. A label is almost surely not itself a sampled mark, and lies within the unique positive-length gap bounded by its two adjacent marks. Let $L^r_{z,\mathbf r}$ denote its comparison operator, where $\mathbf r$ is the original vector of all independent radii.

Compare sample sizes $r$ and $2r$. Each old adjacent segment $C$ carries a set of original labels. After adding the $r$ new objects, their new gaps lie inside the old gap. Within each old segment group these original labels by the newly formed segment and by the chosen endpoint and formula on each of the two levels. There are at most $D^{O(1)}J_C$ such groups $G$ in $C$; put $m_G=\#G$. These groups partition all original labels, so $\sum_G m_G=N$. In every group both comparison vector families are functions of the first coordinate $y$ alone, of complexity $D^{O(1)}$, independent of the sample size.

Let $\Pi_C$ be the orthogonal frequency projection onto frequencies whose own marker lies strictly in height between the two old endpoints on at least one column of $C$. This frequency event has $\mu$-measure at most $p_C$, because a strict height insertion is an insertion regardless of the independent priority. Thus $\norm{\Pi_C f}_2^2\leq p_C\norm f_2^2$. For any label of $G$ the bad frequency events in both \eqref{sampleid} identities are contained in this same event: a new test mark closer than the nearest existing mark must lie strictly in the old gap, including when the nearest existing gap is the smaller new one. The exact equality at each radius then gives
\[
 (L^{2r}_{z,\mathbf r}-L^r_{z,\mathbf r})f
 =(L^{2r}_{z,\mathbf r}-L^r_{z,\mathbf r})\Pi_C f.
\]
The projection is shared by all labels in the group. Applying Lemma~\ref{substitute} to each comparison and the established curve bound to the two corresponding families bounds the squared norm of the group maximum of the difference by
$D^{O(1)}\log^2(2+m_G)p_C\norm f_2^2$.
 
Sum these group squares, then take expectation. By $\log^2(2+m)\leq C m^{1/4}$ for $m\geq1$, H\"older with exponents $4$ and $4/3$, and concavity of power $3/4$,
\begin{align*}
 \E\sum_G p_{C(G)}\log^2(2+m_G)
 &\leq C N^{1/4}\E\left(\sum_G p_{C(G)}^{4/3}\right)^{3/4}\\
 &\leq D^{O(1)}N^{1/4}
 \left(\E\sum_C J_Cp_C^{4/3}\right)^{3/4}\\
 &\leq D^{O(1)}N^{1/4}r^{1/2}.
\end{align*}
The last step is Lemma~\ref{conflict} with $b=4/3$. Hence the maximal difference has norm at most
$D^{O(1)}N^{1/8}r^{1/4}\norm f_2$
in the product measure of the sample and spatial variable.

For each fixed label and radius vector telescope exactly,
\[
 A_{z,\mathbf r}=L^1_{z,\mathbf r}
 +\sum_{0\leq j<J}(L^{2^{j+1}}_{z,\mathbf r}-L^{2^j}_{z,\mathbf r})
 +(A_{z,\mathbf r}-L^{2^J}_{z,\mathbf r}).
\]
The initial comparison has at most $D^{O(1)}$ one-dimensional groups, so costs $D^{O(1)}\log(2+N)\norm f_2$. The terminal remainder has cost $D^{O(1)}(N/2^J)^{1/2}\norm f_2$ by \eqref{minprob} and the single-label error estimates. Take the maximum over labels and radii in the telescoping expression, then the $L^2$ norm over sample and space, using the triangle inequality. The middle sum is bounded by
\[
 D^{O(1)} N^{1/8}\sum_{j<J}2^{j/4}\norm f_2
 \leq D^{O(1)}N^{1/8}(2^J)^{1/4}\norm f_2.
\]
Since $2^J\asymp\sqrt N$, all three terms are $D^{O(1)}N^{1/4}\norm f_2$. The original smooth maximum is independent of the sample, so its product-space norm equals its spatial norm. Transfer from smooth to positive averages as before. This completes the proof on a single two-dimensional prepared cell. Combining all such cells and lower-dimensional exceptional pieces by a square sum adds only a polynomial complexity factor, proving the assertion.
\end{proof}

Proposition~\ref{two} supplies the base for the higher-dimensional induction of Section~7. Together with the zero- and one-dimensional cases, it proves Theorem~\ref{groups} for every fixed dimension. In projective directions take the finitely many standard affine representative charts; each vector is normalized while preserving its full-radius maximum. Complexity and dimension remain bounded as required. The upper bound for positive line averages in Theorem~\ref{main} follows.
\section{Almost orthogonality inside the parameter carrier}
For a prepared graph of dimension $k\geq1$ with vector functions and their chains, choose a polynomial $P$ of degree $L\geq1$ in either the parameter or original graph coordinates. Suppose the wall $\Omega=Z(P)$ on this graph has dimension less than $k$. Denote its complementary connected components by $C$, put $E_C=E\cap C$, and $E_*=E\setminus\Omega$. Write $\A_F$ for the maximal absolute smooth average on labels $F$, with any prescribed allowable set of radius vectors. This allowable set may be the entire positive orthant.

\begin{theorem}\label{partition}
There are endpoint comparison vector groups $W(z)$ for $z\in E_*$, drawn from a semialgebraic graph of dimension at most $k-1$ and complexity $(DL)^{O(1)}$, and orthogonal Fourier projections $\Pi_C$ determined by the geometry, with
\begin{equation}\label{orth}
 \sum_C\norm{\Pi_Cf}_2^2\leq D^{O(1)}L^{k-1}\norm f_2^2.
\end{equation}
Put $\mathcal B_F=\M_{W(F)}$, with all independent radii. Then
\begin{align}
 \norm{\A_E f}_2\leq{}&\norm{\A_{E\cap\Omega}f}_2+C\norm{\mathcal B_{E_*}f}_2\notag\\
 &+\left(\sum_C(\norm{\A_{E_C}(\Pi_Cf)}_2+
 C\norm{\mathcal B_{E_C}(\Pi_Cf)}_2)^2\right)^{1/2}.\label{inputpartition}
\end{align}
In particular the final term is at most
$D^{O(1)}L^{(k-1)/2}\max_C(\norm{\A_{E_C}}_{2\to2}+\norm{\mathcal B_{E_C}}_{2\to2})\norm f_2$.
The power $L^{k-1}$ in \eqref{orth} cannot in general be reduced for this geometric projection family.
\end{theorem}
\begin{proof}
For a label $(y,t)\in C$, take the maximal open interval $(a,c)$ of that vertical fiber containing $t$ and missing the wall. Its graph lies wholly in $C$ by connectedness. Both endpoints are on the wall or the prepared boundary. As comparison vectors, use all the chain columns at both endpoints; concatenate the vectors as needed for the finite alternative expansions of Lemma~\ref{substitute}. For fixed $y$ there are only finitely many interval endpoint pairs. The set of all resulting $(y,a,c)$ is specified by a fixed-variable semialgebraic formula, using the condition that the interval is a maximal wall-free subinterval in the fiber. Its complexity is $(DL)^{O(1)}$ and its fibers over $y$ are finite, so its dimension is at most $k-1$. The comparison graph obtained by evaluating the endpoint column functions has the same dimension bound and comparable complexity. This selection applies to vertical fibers of arbitrary intersection type with the wall. Notice that the original endpoint directions remain on the actual carrier or its prepared limits, and the additional vectors are its derivatives along those same fibers.
 
Define the frequency set $\Gamma_C=\{\xi:\xi\cdot X_{i,j}(z)=0\text{ for some }i,j,z\in C\}$ and let $\Pi_C$ be Fourier restriction to $\Gamma_C$. These sets are measurable as semialgebraic projections. For almost every $\xi$ the union $Y_\xi$ of all scalar zero sets on the parameter graph has dimension at most $k-1$ by Section~3 and complexity $D^{O(1)}$. The bound \eqref{branches} for $Y_\xi\setminus\Omega$ is $D^{O(1)}L^{k-1}$; each connected component of this set lies in one component $C$ of the original complementary graph. Thus at most that many $C$ have $\xi\in\Gamma_C$. Plancherel and integration of this multiplicity establish \eqref{orth}.
 
On frequencies outside $\Gamma_C$ the scalar functions have no interior zeros on the chosen interval $(a,c)$, so the endpoint expansion identity \eqref{exact} and Lemma~\ref{substitute} give an operator $L_{z,\mathbf r}$ with the same multiplier there. Consequently for all allowed radius vectors
\[
 A_{z,\mathbf r} f=L_{z,\mathbf r} f+
 A_{z,\mathbf r}\Pi_C f-L_{z,\mathbf r}\Pi_C f .
\]
The global comparison of the first term is controlled by $\mathcal B_{E_*}$. For both other terms take the absolute maximum first inside each $C$ and then use the square sum over $C$. Lemma~\ref{substitute} provides exactly the last comparison in \eqref{inputpartition}. The triangle inequality, including the original directions on the wall, proves that estimate. Its operator-norm form follows by \eqref{orth}. The original average and its restrictions can use exactly the originally allowed radii, since the identity was proved at every fixed radius vector.
 
For the sharp power, on the flat graph $(1,z_1,\ldots,z_k)$ over a cube, split each coordinate into $\asymp L/k$ subintervals with the product of the corresponding linear polynomials (for large $L$, use integer parts; constants for smaller $L$ are immaterial). Consider a frequency giving a horizontal hyperplane through one interior horizontal layer, strictly away from its two bounding horizontal wall levels. That hyperplane intersects on the order of $L^{k-1}$ open cells in that layer. A sufficiently small open perturbation of the frequency retains an intersection in every one of these finitely many cells. Therefore the multiplicity of the projections defined from the zero sets is bounded below by a constant times $L^{k-1}$ on a positive-measure frequency set. By Plancherel, inputs supported there attain this order in \eqref{orth}. This establishes sharpness of $k-1$ for the geometric projections in \eqref{orth}.
\end{proof}

\begin{remark}
If the wall contains an entire prepared graph, retain it as part of the wall term; the lower-dimensional descent applies only to the other components. On several prepared graphs apply the theorem on each and sum their squares with the polynomial complexity factor. The operators on smaller graph pieces are bounded by the corresponding original-cell operators if one preserves the same allowable labels and radii there. This almost-orthogonality statement retains an interior-cell comparison term in addition to the global endpoint term. It thus differs from the spherical formulation in \cite[Section 6]{survey}; the advantage is that all the data are on actual graph fibers and may be used in a subsequent lower-dimensional argument.
\end{remark}

\section{Directional signs and genuine Hilbert truncations}
We give the extension needed to pass from positive averages to singular integrals. In addition to $s$ vectors $V_i(z)$, suppose each label gives $q$ nonzero vectors $U_j(z)$ of the same semialgebraic complexity. Let $\Psi$ be a fixed smooth compactly supported function of $s$ real variables. Define the linear multiplier family
\begin{equation}\label{signmodel}
 \Psi((r_i\xi\cdot V_i(z))_{i=1}^s)
 \prod_{j=1}^q\sgn(\xi\cdot U_j(z)) .
\end{equation}
Either list may be empty.
\begin{proposition}[Augmented maximal bound]\label{signprop}
The family's $L^2$ maximal norm over at most $N$ labels and all independent radii is bounded by $C_\Psi D^{O(1)}\Phi_k(N)$, with $C_\Psi$ controlled by finitely many derivative and support bounds. A fixed polynomial number of choices of the joint smooth function is permitted by taking a square sum over them.
\end{proposition}
\begin{proof}

For a single label the product of signs is an $L^2$ contraction. Apply this contraction to the input first, then use the formal-coordinate inverse Fourier kernel estimate from Lemma~\ref{substitute} for the joint compact smooth function and the single fixed directional group. This gives the single-label estimate for general joint smooth factors. Rescale a fixed support bound to the unit box by absorbing it into the independent radii. In every possible comparison expansion replace the first factor by
\[
 \Psi((\sum_a y_{ia})_i)\prod_{i,a}\psi(y_{ia}/B).
\]
This is again one fixed joint compact smooth function of the formal variables. Its support radius and each finite-order derivative bound grow at most polynomially in the previous bounds and $B$. For the finite set of alternative expansions the inclusion-exclusion construction produces finitely many such functions with the same bounds. In these expressions negative scale factors can be absorbed in the corresponding formal-coordinate sign of the smooth argument; there are only finitely many possible sign and zero patterns, and one may group according to the pattern. The radius remains positive and independent. Each group has a fixed smooth cutoff independent of its label.

Normalize the sign vectors by components exactly as before, preserving any orientation sign as a fixed factor or a finite grouping. In the curve construction append their scalar zeros to the list defining $\mathcal B_I$. The zero count is still bounded because the sign vectors have their own normalized derivative chains. On a good interval the sign at $t$ is identical to the sign at $a$, ignoring the measure-zero set where a fixed endpoint sign pairing vanishes. Thus the comparison now consists of the same smooth multiplier in the endpoint vectors multiplied by a fixed directional sign product. Its fixed-vector maximal bound is unchanged. Both the path identity and the overlap argument of Section~4 remain valid, giving the curve logarithm for this augmented class.

In the higher-dimensional construction append the zeros of the original sign pairings to the sample marks. On good frequencies, each sign at the current label equals its sign at the nearest marker $e$, because there is no interior zero on the connecting segment. The endpoint pairing zero occurs only on a hyperplane for each fixed chosen marker of the finite sample and labels; discard that null set. This sign comparison uses the \emph{same} marker even when the smooth factor uses the far-marker fixed basis. Thus the enlarged comparison family still depends only on $y$ through at most one marker function and the prepared formula. If there is no smooth part, only the sign markers and sentinels are necessary. All exact comparison identities outside the bad events still hold at the fixed original radii. The single-label error remains bounded as before because a sign product is contractive and the formal smooth kernels have uniform polynomial bounds.
 
It follows that the same grouping and probability estimate \eqref{descent} holds for the augmented class, each comparison using its lower-dimensional version with enlarged but fixed numbers of smooth and sign vectors. In dimension two the conflict lemma is unchanged, since the number, existence and ordering changes of the additional mark functions have the same polynomial bounds. The two-level difference estimate uses the just-proved augmented curve bound on the same projections $\Pi_C$. The telescope and dyadic sum therefore give the fourth-root estimate. The induction for $k\geq3$ is again the concavity argument of Section~7. All derivative and support bounds remain polynomial with a fixed number of iterations. This proves the claim for \eqref{signmodel}.
\end{proof}
\medskip\noindent\textbf{Passing to genuine Hilbert truncations.}
\begin{proof}[Proof of the Hilbert upper bound]
 
For the actual truncated Hilbert transform, use one smooth and one sign vector, both $v$, and the multiplier $-i\sgn(\xi\cdot v)\varphi(\varepsilon\xi\cdot v)$, taking the same $\varphi(0)=1$ as before. The one-dimensional Hilbert kernel convolved with $\check\varphi$ differs from the truncation kernel with cutoff one by an integrable kernel $K$ satisfying
\[
 |K(t)|=\left|\frac{\mathbf1_{|t|>1}}{\pi t}-H\check\varphi(t)\right|
 \leq C(1+|t|)^{-2}.
\]
On bounded intervals the bound follows because the Hilbert transform of the Schwartz function is bounded: the singularity in the principal value integral is removed by subtracting the value at the center, leaving a bounded derivative term and an integrable tail. For $|t|$ large, using $\int\check\varphi=1$, integrate over $|u|\leq|t|/2$ and use
$1/(t-u)-1/t=u/[t(t-u)]$, giving a bound $C|t|^{-2}\int |u\check\varphi(u)|\dd u$. For the rest of the integral the Schwartz tail is rapidly decaying; near $u=t$ subtract $\check\varphi(t)$ on $|u-t|<1$ to estimate the principal value by its rapidly decaying derivative there, and outside that neighborhood bound the remaining absolute integral by the tail. Also the omitted tail of $t^{-1}\int\check\varphi$ is rapidly decaying. This proves the displayed estimate.
 
Dilation by $\varepsilon$ and dyadic annuli give pointwise domination of this kernel error by a constant times the positive line maximal operator in that direction. Thus after maximizing over all radii and labels the real truncation is bounded by the signed smooth model and the already proved positive model, giving direct additive domination. On Schwartz inputs the equality applies directly. The one-dimensional maximal Hilbert operator is bounded on $L^2$; Fubini along each line and finitely many directions allow extension by density, with the actual truncated integrals recovered as usual by locally integrable line slices. This proves the Hilbert upper bound of Theorem~\ref{main}.
\end{proof}
\section{Sharp lower bounds on every fixed projective carrier}
\medskip\noindent\textbf{Projective reduction.}
Let $Z$ be a semialgebraic direction set of positive dimension $k$. Choose a point in an embedded smooth $k$-dimensional cell and a local nonvanishing representative $v(y)$ of the projective direction. The $k+1$ vectors $v,\partial_1v,\ldots,\partial_kv$ at that point are linearly independent: the derivatives are independent modulo $v$ because the projective chart is immersed. Let $L:\R^n\to\R^{k+1}$ be a surjective linear map sending them to a basis. In a neighborhood the induced map of projective directions has invertible differential at that point, so its image contains a nonempty projective open set in $\RP^k$. A further invertible linear map on the image can arrange that this set contains a fixed-size spherical cap about an axis, since in local affine projective coordinates arbitrary dilation expands some small ball to a prescribed fixed ball. Constants for the lower bound will therefore be independent of the particular carrier.

\medskip\noindent\textbf{Transfer along linear maps.} We justify the transfer of a lower bound from these image directions to the original directions under a surjective linear map. By an invertible linear change of coordinates reduce to ordinary coordinate projection $\R^n=\R^{k+1}\times\R^{n-k-1}\to\R^{k+1}$; Jacobian factors cancel in any ratio of input and output $L^p$ norms, and all radii absorb any nonzero rescaling of direction representatives. For finitely many nonzero image directions choose one original preimage each, denoted $(w_j,u_j)$ with $w_j\ne0$. Given a low-dimensional test function $g$ of compact support, take $f_T(x,x')=g(x)\mathbf1_{[-T,T]^{n-k-1}}(x')$. For finitely many radii, and $x'$ in a subbox shrunk by a fixed width depending on those radii and the chosen $u_j$, the line averages agree exactly with the image averages. The volume ratio of the shrunken subbox to the full subbox tends to one as $T\to\infty$. This proves the lower norm comparison for finite radius maxima by integrating over the remaining variables. Increasing finite sets of positive rational radii and using monotone convergence proves it for the full maximum for these tests. For the Hilbert lower tests below, output $x$ is restricted to a bounded region and $g$ is compactly supported, so on every selected projected line the integration parameter for which $g(x-tw_j)$ is nonzero lies in a uniformly bounded interval, independent of the truncation cutoff. The same subbox argument therefore works for the full truncated integrals directly. The same reasoning proves weak norm comparisons.
 
\medskip\noindent\textbf{The small-ball test.} In $\R^{k+1}$, when $k\geq2$, choose a net of angular mesh $\delta=C_kN^{-1/k}$ in the fixed cap with at most $N$ directions for sufficiently large $N$. The elementary covering bound follows by using a regular grid in local $k$-dimensional cap coordinates, with a fixed Lipschitz constant. Use $g=\mathbf1_{B(0,3\delta)}$. On a smaller fixed output cap and radial range $1/4<|x|<1/2$, some chosen direction has angle $O(\delta)$ with $x$. Its line stays within distance $3\delta$ of the origin over an interval of length at least $c\delta$ about the closest point (choose the net constants so the angular distance at radius $1/2$ is at most $\delta$). A segment of fixed length containing that interval gives $M_Vg(x)\geq c\delta$. For the Hilbert transform, with direction oriented toward $x$, the same interval is at positive parameter bounded away from zero, and the negative half of the line avoids the small support. A small cutoff thus gives $H_V^*g(x)\geq c\delta$. The output region has volume at least a constant independent of $N$, while $\norm g_2\asymp\delta^{(k+1)/2}$. The norm ratio is bounded below by $c\delta^{-(k-1)/2}=cN^{(k-1)/(2k)}$.

\medskip\noindent\textbf{The curve test.} For $k=1$, work in a fixed planar angular arc with a net of at most $N$ directions at mesh $C/N$. Put
\[
 g(x)=|x|^{-1}\mathbf1_{\{1/N<|x|<1\}},\qquad
 \norm g_2^2=2\pi\log N .
\]
For an output point in a smaller chosen arc with $N^{-1/2}<r=|x|<1/4$, take a nearby unit direction $v$. With $t=r-s$ and $C_1/N<s<r/2$, take $C_1=\max(2,C/2)$, where $|x-rv|\leq Cr/N$. Then $|x-rv|\le C/(4N)\le C_1/(2N)<s/2$, so $s/2\le |x-tv|\le3s/2$. In particular $1/N<|x-tv|<3r/4<1$, and the integrand lies on the support of $g$. The centered average with radius $r$ is at least $c\log(Nr/(2C_1))/r$. Its squared integral over the output arc and radial interval is at least
\[
 c\int_{N^{-1/2}}^{1/4}\frac{\log^2(Nr/(2C_1))}{r}\dd r
 \geq c' (\log N)^3
\]
for all sufficiently large $N$, because the logarithm is bounded below by a constant times $\log N$ throughout that range and its logarithmic radial length is comparable to $\log N$. After dividing by the input squared norm this gives the lower bound $c\log N$.
 
For the Hilbert transform choose cutoff $r/4$. On the same positive interval $t=r-s\geq r/2$ and $t\leq r$, its weighted contribution is at least the same order $c\log(Nr/(2C_1))/r$. All other positive contributions are nonnegative. On the negative side $t=-u$, $u>r/4$, the near alignment of $x,v$ gives $|x+uv|\geq c(r+u)$. The adverse contribution is bounded by
\[
 C\int_{r/4}^\infty\frac{\dd u}{u(r+u)}\leq C'/r .
\]
This is smaller than half the displayed positive lower bound for sufficiently large $N$, uniformly in the selected radial range. The same square-integral computation proves the logarithmic Hilbert lower bound.
 
For bounded $N$ (or a zero-dimensional nonempty carrier) one fixed direction gives a positive constant lower norm: a nonzero line average approximates the input at small radii, and a nonzero Hilbert transform of a suitable smooth compactly supported function on a line has nonzero truncated output, transferred by Fubini or the above product-box argument. Adjusting the constants finishes Theorem~\ref{main} at $p=2$. The lower bounds use suitably chosen subsets of each fixed carrier; the logarithmic test uses the full multiscale radius range.

\section{Plane families and codimension}
\begin{proof}[Proof of Theorem \ref{plane}]
\medskip\noindent\textbf{The dimension bound.}
Represent a $d$-plane by its orthogonal projection matrix. There are finitely many semialgebraic coordinate charts of fixed complexity in which it has an orthonormal frame, obtained by selecting independent coordinate projections and applying Gram--Schmidt. In this frame the $d$-dimensional ball of radius $R$ is contained in the cube $[-R,R]^d$, so the positive disk average is controlled by model \eqref{group} with the $d$ frame vectors. This yields the dimension-$k$ upper bound directly from Theorem~\ref{groups}, and Theorem~\ref{partition} can be applied on the actual carrier charts in the original projection coordinates. If one wishes to retain the smooth disk average itself in the partition comparison, choose a radial compact smooth multiplier $\varphi_d$ on $\R^d$ with inverse transform nonnegative and bounded below by a positive constant on the unit ball. Its construction by autocorrelation of a radial small bump is the same as for $\varphi$. Its multiplier on the plane has argument $(R\xi\cdot V_i)_i$, independent of the orthonormal frame. In Lemma~\ref{substitute} replace the first product by this joint smooth function (supported in the unit ball, hence in the unit box); the proof of the exact radius identity and formal-variable kernel estimate is unchanged. The comparison model uses independent radii as before. This proves the asserted partition scheme for plane families in addition to line families.

\medskip\noindent\textbf{The codimension bound.} We improve the upper bound when $k$ exceeds $c=n-d$. In finitely many coordinate splittings $\R^n=\R^d\times\R^c$, write the relevant planes as graphs
\[
 \sigma=\{(t,A_\sigma t):t\in\R^d\},
 \qquad\norm{A_\sigma}\leq C_n .
\]
Indeed, for an orthonormal frame matrix choose a largest absolute $d$-row minor; Cauchy--Binet shows its absolute value at least $\binom nd^{-1/2}$, and Cramer's rule gives the uniform bound on the graph coefficients. These selections and graph maps are semialgebraic. The change of surface measure contributes $\det(I+A_\sigma^\top A_\sigma)^{1/2}\leq C_n$. Also $|(t,A_\sigma t)|<R$ implies $|t|<R$. In polar coordinates in $\R^d$, the radial weight on that region is at most $R^{d-1}$. Therefore on one chart
\[
 M_\Sigma f(x)\leq C_n\int_{S^{d-1}}\sup_{\sigma\in\Sigma,\ R>0}
 \frac1{2R}\int_{-R}^R
 |f(x-u(\omega,A_\sigma\omega))|\dd u\dd\mathcal H^{d-1}(\omega) .
\]
The outer integral uses ordinary surface measure (counting measure on the two-point sphere for $d=1$). For a fixed $\omega$, every direction on the right belongs to the same $(c+1)$-dimensional linear space $\R\omega\oplus\R^c$. The affine slope carrier
$Z_\omega=\{A_\sigma\omega:\sigma\in\mathcal Z\text{ in this chart}\}$
is semialgebraic of complexity $D^{O(1)}$, by eliminating a fixed number of matrix and parameter variables, uniformly for every $\omega$. Its dimension is at most $\min(k,c)$ by the dimension bound on semialgebraic images. Use Theorem~\ref{main} on directions $(\omega,A_\sigma\omega)$ in that fixed subspace and integrate over the orthogonal complement by Fubini. All constants are uniform in $\omega$. Minkowski's integral inequality in the displayed formula, followed by the finite chart sum, proves
\[
 \norm{M_\Sigma}_{2\to2}\leq C_nD^{C_n}\Phi_{\min(k,c)}(N).
\]
The functions $\Phi_j(N)$ are ordered up to a dimension-dependent constant for $N\geq1$ (the logarithm is bounded by a constant times $N^{1/4}$); thus any uniform smaller upper bound on $\dim Z_\omega$ for almost every $\omega$ can be substituted as well. For the full Grassmannian the fixed ambient complexity absorbs the factor in $D$.
 
\medskip\noindent\textbf{Sharpness over carrier classes.} For sharpness let $j=\min(k,c)$ and take a fixed $(d-1)$-dimensional plane $U$. Consider the family $U\oplus\ell$, where $\ell$ ranges over lines in a fixed $(j+1)$-dimensional subspace of $U^\perp$. This is a $j$-dimensional bounded-complexity family. The disk on $U\oplus\ell$ of radius $R$ contains the product of the $U$-ball of radius $R/2$ and the interval of radius $R/2$ in $\ell$. Taking an input independent of the $U$ variable on a large box and restricting that output variable to a slightly smaller box gives, up to a dimension constant, the line positive averages in $U^\perp$. More explicitly for any fixed finite list of radii, choose the shrinkage width greater than their maximum so all $U$-translations in the test remain within the large box. The normalized integral over the $U$-ball then gives a constant times the line average, since its volume is proportional to $R^{d-1}$. Let the box grow, then take increasing finite radius lists as in the line projection argument. Thus the line lower bounds apply. When $k>c$, use a graph chart with $d-1$ fixed coordinate directions and allow the slope matrix's column corresponding to the remaining direction to vary in all $c$ entries. This already contains the $c$-dimensional family of the indicated form on its affine chart. Allow another $k-c$ entries to vary freely while fixing all other entries, giving a semialgebraic graph of dimension $k$ and bounded complexity. Its Pl\"ucker coordinates are polynomial minors and the inverse on the graph chart is rational. Hence the dimension is exactly $k$, and its projective Zariski closure is an algebraic carrier of the same dimension and bounded complexity. It contains the original $c$-dimensional graph piece, so inherits the lower bound. For $k=0$, a single plane suffices. This proves Theorem~\ref{plane}.
\end{proof}

\section{Estimates below exponent two}
The weak $(1,1)$ inequality for a single line positive maximal operator or actual maximal Hilbert truncation is the one-dimensional inequality, integrated along parallel slices. For a single $d$-plane positive maximal operator use the $d$-dimensional Hardy--Littlewood maximal inequality on each parallel plane. The weak $(1,1)$ bound for a maximum of $N$ such operators is therefore at most $C_n N$, by summing the measures of their level sets. For $1<p<2$ and $k\geq2$, interpolate the weak $(1,1)$ bound with the $L^2$ bound of Theorem~\ref{main}. If $1/p=1-\vartheta/2$, the resulting power of $N$ is
\[
 1-\vartheta+\frac{k-1}{2k}\vartheta
 =\frac{(k+1)/p-1}{k}.
\]
The small-ball test in the proof of the lower bound has input $L^p$ norm comparable to $\delta^{(k+1)/p}$ and output at least $c\delta$ on a region of fixed positive volume. Taking $\delta\asymp N^{-1/k}$ gives precisely the same power. The projected compact test transfers to every positive-dimensional carrier as already proved. At $p=1$ the same small-ball test works also for $k=1$: its $L^1$ norm is comparable to $\delta^{k+1}$ and the output exceeds $c\delta$ on a set of fixed positive volume, so the weak norm ratio is at least $c\delta^{-k}\asymp N$. This proves the remaining statements of Theorem~\ref{main}. For the class of $k$-dimensional plane carriers the same conclusions hold with $j=\min(k,n-d)$ in place of $k$ when $j\geq2$, by the plane estimates and the common fixed $(d-1)$-plane construction. For $k=1$ or $j=1$, interpolation supplies upper estimates with logarithmic factors, and determining the sharp logarithmic power in this range is a separate question.

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning, proof development, manuscript preparation, bibliographic searches, revision, and \LaTeX{} typesetting. The authors take full responsibility for the content of this paper.


\begin{thebibliography}{99}
\bibitem{baronebasu}
S. Barone and S. Basu, Refined bounds on the number of connected components of sign conditions on a variety, \emph{Discrete Comput. Geom.} \textbf{47} (2012), 577--597. arXiv:1104.0636.
\bibitem{basu}
S. Basu, \emph{Algorithms in real algebraic geometry: a survey}, arXiv:1409.1534, 2014.
\bibitem{varieties}
F. Di Plinio and I. Parissis, Maximal directional operators along algebraic varieties, \emph{Amer. J. Math.} \textbf{143} (2021), 1463--1503.
\bibitem{subspace}
F. Di Plinio and I. Parissis, Maximal subspace averages, \emph{Adv. Math.} \textbf{410} (2022), 108749. arXiv:2107.02109.
\bibitem{survey}
F. Di Plinio and I. Parissis, Maximal directional singular integrals, arXiv:2610.02483v1, 2026.
\bibitem{curves}
F. Di Plinio and I. Parissis, Directional maximal functions along algebraic curves, arXiv:2611.15517v1, 2026.
\end{thebibliography}
\end{document}